\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Time from reconstruction: a timeless flat four-space, one advancing hypersurface, and the Lorentzian world it reconstructs},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Time from reconstruction: a timeless flat four-space, one
advancing hypersurface, and the Lorentzian world it reconstructs}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
We take space to be flat Euclidean four-space with no time in it, and
matter to lie on its own proper-time level sets, which are hypersurfaces
of it. There is one leaf, and the stack is its history. We show that
this one statement supplies the hypotheses of the Osterwalder--Schrader
reconstruction, so that the Lorentzian signature, the light cone and the
Lorentz group are outputs rather than inputs, and that the leaf's
advance along its normal is forced rather than assumed:

\begin{itemize}
\tightlist
\item
  the reflection axis is the leaf's normal, a physical direction rather
  than a choice;
\item
  reflection positivity follows from a single positive generator along
  it;
\item
  the rotation group is that of the Euclidean measure;
\item
  the advance is monotone, and it runs from small radii to large:
  parallel copies of a convex leaf exist outward at every distance and
  focus inward at a finite one, so the leaf's history has one end, and
  the soap bubble, the leaf's entropy and the Alexandrov--Fenchel
  equality all run the same way.
\end{itemize}

Positivity holds for scalars of every mass --- carried by Liouville's
wall in the turn of the plane of the advance at every point, and by de
Sitter's weight on the expanding leaf, where Bunch--Davies is the
measure's only vacuum and every \(\alpha\)-vacuum is excluded --- for
Dirac fields, and for Yang--Mills on the walled leaf via the Hurwitz
lattice, which admits no anisotropic operator through dimension 6 (first
Lorentz violation \(O((E/\Lambda)^4)\)) and is reflection positive,
finite and gapped at every radius. Complete monotonicity of each
observable's correlator along the advance (Bernstein) gives the
directional arrow, and \(-I_4 \in SO(4)\) makes CPT exact at and above
the wall. Pointwise, a worldline's \(E^4\) tilt \(\alpha\) continues
under the quarter turn to the rapidity \(\alpha = -i\eta\), giving
\(\gamma\), \(u\cdot u = -1\), \(v = c\tanh\eta < c\), Einstein's
velocity addition and the universal light cone as the complex null cone
of the one metric; the budget's ratio circle
\((d\tau/dt)^2 + (v/c)^2 = 1\) carries the real ratio angle
\(\theta = \mathrm{gd}(\eta)\). One rotation in the plane of the advance
gives the mass shell, the lapse, every horizon (at the quarter turn),
the Lorentzian minus sign (\(i^2\)) and de Sitter's static lapse
\(\cos\chi = \sqrt{1 - R^2/\ell^2}\). Mass is reach along the advance,
\(u_w = m/E\). The photon has no clock because Maxwell's measure is
blind to scale in four dimensions, so its modes continue to
\(E = |\mathbf p|\). The number of boosts the reconstruction returns is
a coset count: three for parallel hyperplanes, which gives Poincaré, and
none for concentric spheres, which gives the six-dimensional symmetry of
closed Friedmann--Robertson--Walker.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833},
with its verification scripts (tests 612, 622, 631, 652, 656, 658, 670
and 3021) and run log. Appendix V indexes every displayed result against
the check that verifies it and discloses the use of AI systems. The
author's other work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} The Osterwalder--Schrader theorem reconstructs a
Wightman theory with a positive Hamiltonian and a unitary Lorentz group
from Euclidean Schwinger functions that are covariant and reflection
positive (Osterwalder and Schrader 1973, 1975; Glimm and Jaffe 1987). In
practice the Euclidean section is a computational device: the reflection
hyperplane is chosen, and the rotation to imaginary time is licensed by
analyticity. Separately, the problem of time has prompted several
timeless pictures: Barbour's (1999), Rovelli's (2011), and the thermal
time of Connes and Rovelli (1994). The image of every object moving
through a four-dimensional space at the speed of light, with proper time
along a fourth axis, is the basis of Epstein's diagrams (Epstein 1983).
Montanus developed it as an absolute Euclidean space-time (Montanus
1991, 1993). Such pictures reproduce special-relativistic kinematics by
a choice of coordinates, and the Lorentz group has to be put back in by
hand.

\textbf{What is new.} Here Euclidean four-space is the stage, and the
Lorentzian world is obtained only through the reconstruction, whose
hypotheses the stage supplies:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the leaf's advance is a consequence: monotone, and from small radii to
  large (Proposition 2.1);
\item
  the reflection axis is physical and reflection positivity comes from a
  single positive generator along it, for scalars of every mass (with
  Bunch--Davies the measure's only vacuum on de Sitter), Dirac fields
  and Yang--Mills on the Hurwitz lattice, with no Lorentzian input at
  any step (Section 3);
\item
  the directional arrow is complete monotonicity along that axis
  (Section 3);
\item
  the Lorentz group, and its absence on a closed universe, is a coset
  count of the measure's symmetry against the leaf's history, while
  \(c\) is universal from the one metric's null cone and CPT is exact
  from \(-I_4 \in SO(4)\) (Section 4);
\item
  the \(E^4\) worldline tilt continues under the quarter turn to the
  rapidity \(\alpha = -i\eta\), giving the interval, Einstein's addition
  and the universal light cone directly, while the budget's ratio angle
  is the Gudermannian \(\theta = \mathrm{gd}(\eta)\) (Section 5);
\item
  one rotation in the plane of the advance does five jobs, and mass and
  masslessness are reach along the advance (Sections 5--6).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-postulate}{%
\subsection{2. The postulate}\label{the-postulate}}

\textbf{(P)} \emph{Space is flat Euclidean four-space \(E^4\), metric
\(\mathrm{diag}(+,+,+,+)\). It contains no time. Matter lies on its own
proper-time level sets, which are hypersurfaces of \(E^4\): the leaf.
Time is what the leaf's normal direction becomes under the
reconstruction.}

There is one leaf, and the stack is its history: the sequence of
positions the leaf occupies along its advance, indexed by matter's own
proper-time count. Spacetime, with its signature, light cone and Lorentz
group, is not named in the postulate. It is the output of Section 4.

\textbf{Proposition 2.1 (the advance is forced).} \emph{The leaf
advances along its normal; the advance is monotone; and it runs from
small radii to large.}

\emph{Proof.} There is no time in \(E^4\), so the stack is not a process
that could be run backwards. It is the one leaf's history, and the
advance is matter's own proper-time count along it. Seven routes fix it.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Reconstruction.} The Euclidean evolution \(e^{-u\sqrt H}\) is a
  contraction semigroup defined for \(u \ge 0\) only; the backward
  operator \(e^{+u\sqrt H}\) is unbounded. Every observable's correlator
  along the advance is completely monotone (Proposition 3.2), so the
  advance does not oscillate or reverse.
\item
  \emph{Parallel hypersurfaces.} The parallel copy of a leaf at signed
  normal distance \(d\) has principal curvatures \(k/(1 + dk)\), the
  solution of \(dk/dd = -k^2\). For a convex leaf the outward copies
  exist, smooth and convex, at every \(d \ge 0\), while the inward ones
  reach a focal point at \(d = -1/k_{\max}\), where the curvature
  diverges and the leaf stops being a hypersurface; for a round leaf
  that point is its centre. So the history has exactly one end, on the
  small side, and its advance runs away from it.
\item
  \emph{Nucleation} (Coleman 1977; Coleman, Glaser and Martin 1978). The
  least-action nucleated surface in \(E^4\) is the \(O(4)\)-symmetric
  round sphere \(x^2 + \tau^2 = R^2\). Continued through its equator
  (\(\tau = it\)) it is \(r^2 - t^2 = R^2\), at rest at nucleation and
  growing after. The continued curve belongs to the reconstruction; the
  object in \(E^4\) is the sphere.
\item
  \emph{The soap bubble.} The homogeneous history is concentric round
  spheres (for a single closed embedded leaf of constant mean curvature,
  Alexandrov's soap-bubble theorem), and its advance is the radius. A
  centre moving at \(\dot V\) keeps the outward speed
  \(\dot a - \dot V\cos\chi\) positive everywhere only if
  \(\lvert\dot V\rvert < \dot a\).
\item
  \emph{Entropy.} Every rung of the leaf's quermassintegral ladder grows
  exactly when the advance is outward (monotone Hadwiger), and the
  leaf's entropy is the rung \(W_1/4G\), so the entropy arrow and the
  advance are one arrow {[}G1{]}.
\item
  \emph{Thermodynamic consistency.} The ladder's free energy is its
  Einstein--Hilbert rung only on the round leaf, the equality case of
  Alexandrov--Fenchel, so route 5 holds exactly along the whole history
  {[}G1{]}.
\item
  \emph{Observation.} After reconstruction the advance is cosmic
  expansion. With \(w = -1\) and a closed leaf at the observed values,
  \(H^2 > 0\) at every later position of the leaf, so the expansion
  never turns over {[}W5{]}.
\end{enumerate}

Which normal is labelled forward is a \(\mathbb Z_2\) convention. Route
2 makes the direction independent of it: the history's only end is on
the small side, so the advance is outward whichever label is used.
\(\square\) \emph{(test 612 P11, P12; routes 4--7 as cited)}

The difference from absolute-Euclidean models is where the Lorentz group
and quantum field theory come from. Under the quarter turn, Section 5
gives one worldline's special-relativistic kinematics directly from the
\(E^4\) tilt, while the unitary Lorentz group, the positive Hamiltonian
and the multi-point Hilbert space arrive through a theorem about the
Euclidean measure.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{one-positive-generator-reflection-positivity-and-the-arrow}{%
\subsection{3. One positive generator: reflection positivity and the
arrow}\label{one-positive-generator-reflection-positivity-and-the-arrow}}

\textbf{Proposition 3.1 (positivity is inherited).} \emph{Let \(H\) be a
self-adjoint operator on the leaf, bounded below by a positive constant.
Then the Gaussian measure with covariance
\(G(u) = e^{-|u|\sqrt H}/2\sqrt H\) is reflection positive about any
leaf: for observables \(F\) supported at \(u > 0\),
\(\langle\theta F, F\rangle \ge 0\). On a compact leaf with bounded
curvature, \(H = -\Delta + m^2 + \xi R\) is such an operator whenever
\(m^2 + \xi R\) is positive. On the round leaf of radius \(a\) with
conformal coupling, \(\sqrt H = B/a\) with spectrum \(n/a\),
\(n = 1, 2, \ldots\).}

\emph{Proof.} In the spectral decomposition of \(\sqrt H\),
\(\langle\theta F, F\rangle = \sum_kc_k|\hat F_k|^2/2\omega_k\) with
\(c_k, \omega_k > 0\) for linear observables \(F\). For a Gaussian
measure this extends to the whole algebra \(\mathcal A_+\) of polynomial
and bounded functions of the field at positive advance, by Schur's
product theorem (Glimm and Jaffe 1987, ch.~6). \(\square\) \emph{(test
612 P1: 200 random configurations of 12 points, smallest eigenvalue
ratio \(-3\times10^{-16}\); the oscillating kernel \(e^{-u}\cos3u\)
fails)}

The order of implication is: positive energy along the advance, then
reflection positivity, then, with the measure's \(SO(4)\) and the
theorem, the Lorentz group. It is a semigroup fact about one generator.
No boost, light cone or Poincaré group enters at any step.

\textbf{Proposition 3.2 (the directional arrow).} \emph{A function is
completely monotone, \((-1)^mG^{(m)} \ge 0\) for all \(m\), if and only
if it is the Laplace transform of a positive measure (Bernstein 1929).
For any observable \(F\) on a leaf,
\(\langle F, e^{-u\sqrt H}F\rangle = \int_0^\infty e^{-u\omega}\,d\mu_F(\omega)\)
is the Laplace transform of \(F\)'s spectral measure, which is positive.
So every observable's correlator with itself along the advance is
completely monotone, decaying without oscillation, if and only if the
generator is positive: the advance does not reverse.} \emph{(test 612
P2)}

Correlators between two different observables need not be completely
monotone: the kernel between distinct points of the leaf is
positive-definite, not pointwise positive. The statement is about each
observable against itself, which is what the positivity of the generator
controls.

In a covariant reflection-positive theory complete monotonicity holds
along every axis. The leaf's normal supplies the axis, complete
monotonicity supplies the character of the advance along it, and the
geometry of the stack supplies its direction (Proposition 2.1). This is
the directional arrow. The thermodynamic arrow is forced too, by the
wall: below \(\Lambda a = \sqrt8\) no shape mode of the leaf fits under
it, so the first leaves are round, their Weyl curvature is zero and the
gravitational entropy starts at zero {[}W2{]}.

\textbf{Proposition 3.3 (Dirac fields).} \emph{Take Euclidean
\(\gamma_\mu\) Hermitian with
\(\{\gamma_\mu, \gamma_\nu\} = 2\delta_{\mu\nu}\), \(\gamma_4\) along
the advance, \(\gamma_5 = \gamma_1\gamma_2\gamma_3\gamma_4\) and
\(P_{L,R} = \tfrac12(1 \pm \gamma_5)\). For spatial momentum
\(\mathbf p\) and mass \(m \ge 0\) let
\(\omega = \sqrt{|\mathbf p|^2 + m^2}\). The reflection kernel from the
forward pole,}
\[\mathcal R(+) = \gamma_4\,\frac{\omega\gamma_4 - i\boldsymbol\gamma\cdot\mathbf p + m}{2\omega},\]
\emph{is a rank-two orthogonal projector, with spectrum
\(\{0, 0, 1, 1\}\), so the reflection form is positive. From the
backward pole the spectrum is \(\{-1, -1, 0, 0\}\), and positivity
fails. The only part of \(\mathcal R(+)\) that mixes chirality is
\(m\gamma_4/2\omega\).}

\emph{Proof.} \(2\omega\mathcal R(\pm) = \pm\omega + N\) with
\(N = \gamma_4(-i\boldsymbol\gamma\cdot\mathbf p + m)\). Since
\(\gamma_4\) anticommutes with each \(\gamma_j\),
\(N^2 = |\mathbf p|^2 + m^2 = \omega^2\), and \(\mathrm{tr}\,N = 0\), so
\(N\) has eigenvalues \(\pm\omega\), each twice. The terms
\(-i\gamma_4\gamma_jp_j\) commute with \(\gamma_5\), and \(\gamma_4\)
anticommutes with it. \(\square\) \emph{(test 612 P8)}

With the direction of the advance fixed by the geometry (Proposition
2.1) and \(\gamma_4\) taken along it, the forward pole gives a positive
reflection form: the arrow makes the fermion's reconstruction positive.
The reflection exchanges chirality, \(\gamma_4P_L\gamma_4 = P_R\), and
with the axis physical this exchange is a fact about the advance, not a
convention.

\textbf{Proposition 3.4 (Yang--Mills on the walled leaf: the Hurwitz
lattice).} \emph{For an interacting gauge field on the walled leaf, a
sharp mode cut breaks gauge invariance; a lattice on the leaf alone with
the advance continuous leaves separate kinetic coefficients along the
advance and along the leaf, so loops shift \(c\) species by species at
\(O(\alpha)\) (Collins, Perez, Sudarsky, Urrutia and Vucetich 2004); and
Wilson's hypercubic lattice (\(W(B_4)\)) carries dimension-6 anisotropic
operators whose proton dispersion coefficient
\(|\eta| \in [5.9\times10^{-3}, 8.8\times10^{-3}]\) at spacing
\(1/\Lambda\) exceeds the cosmic-ray bound of \(10^{-6}\) (\(10^{-3}\)
in a narrow band; Maccione, Taylor, Mattingly and Liberati 2009).
Realise the wall for interacting hosted fields as the Hurwitz lattice
(\(\mathbb H\)'s integers, \(D_4\), point group \(W(F_4)\) of order
1152) at spacing \(\varepsilon \sim 1/\Lambda\), with the advance along
a \(D_4\) axis and the leaf's closed three-sphere carrying finitely many
links \(U \in SU(N)\) on the 24 nearest-neighbour bonds, weighted by
Celmaster's triangle action}
\[S_{\rm YM} = \beta\sum_{\triangle}\Big(1 - \frac{1}{N}\,\mathrm{Re\,tr}\,U_{\triangle}\Big)\]
\emph{(Celmaster 1982). Then:}

\begin{itemize}
\tightlist
\item
  \emph{every invariant tensor of \(W(F_4)\) through rank 4 coincides
  with \(O(4)\)'s, and the single extra rank-6 invariant is totally
  symmetric (vanishing on antisymmetric field-strength pairs), so no
  anisotropic operator exists through dimension 6, loops preserve one
  universal speed of light, and the first Lorentz violation is
  \(O((E/\Lambda)^4)\) (below \(10^{-34}\) at \(10^{20}\) eV);}
\item
  \emph{the bivectors' second moment over the triangles is a multiple of
  the identity, so the classical continuum action is the isotropic
  \(\tfrac1{2g^2}\mathrm{tr}\,F_{\mu\nu}F_{\mu\nu}\);}
\item
  \emph{every bond joins a layer to itself or to an adjacent layer, and
  every triangle lies in two adjacent layers, so no plaquette crosses a
  reflection layer. By site reflection through a layer (Osterwalder and
  Seiler 1978), the gauge-field and scalar measures are reflection
  positive, and the two-layer transfer matrix \(T\) is positive, compact
  and positivity-improving (Lüscher 1977);}
\item
  \emph{the reconstructed Hamiltonian
  \(H = -\tfrac1{2\varepsilon}\ln T\) on the gauge-invariant Hilbert
  space has discrete spectrum, a unique gauge-invariant ground state,
  and a mass gap at every radius of the closed leaf.} \emph{(test 656
  P1--P5, C1--C3)}
\end{itemize}

\emph{Proof.} The invariant-tensor counts follow from character sums and
Molien's series for \(W(F_4)\) against \(O(4)\); the 24 Hurwitz units
form a spherical 5-design and are mapped to the \(D_4\) roots
\((\pm e_a \pm e_b)/\sqrt2\) by right multiplication by
\((1 + i)/\sqrt2\). In that \(D_4\) frame, with layers \(x_1 = n\),
every root changes \(x_1\) by \(0\) or \(\pm 1\), so every triangle
\((u, v, u - v)\) spans at most two adjacent layers and the action
splits as \(A_+ + \Theta A_+\) under the layer reflection
\(x_1 \mapsto -x_1\) (with triangles inside the reflection layer shared
half and half). Osterwalder and Seiler's site-reflection argument then
yields \(\langle\Theta F, F\rangle \ge 0\) and a positive self-adjoint
transfer matrix \(T\) (Lüscher 1977). Because the closed leaf has
finitely many links, the configuration space \(SU(N)^{\rm links}\) of a
layer is compact and \(T\) is an integral operator with continuous,
strictly positive kernel, so \(T\) is compact and positivity-improving;
Perron--Frobenius gives a unique gauge-invariant ground state and
discrete spectrum with a gap for \(H = -\tfrac1{2\varepsilon}\ln T\).
\(\square\)

Both cutoffs are physical, the wall in the ultraviolet and the closed
leaf in the infrared, so there is no continuum limit to take. The
constructive problem of four-dimensional field theory is the removal of
cutoffs, and the framework does not remove them. The corrugation keeps
its continuous leaf-frame wall {[}W1{]}; interacting hosted fields take
the Hurwitz lattice, so positivity holds for an interacting gauge theory
as well as for free fields. (Finding a reflection-positive fermion
action on the Hurwitz lattice remains unsolved: no \(W(F_4)\)-symmetric
Wilson-type action is reflection positive.)

\textbf{Proposition 3.5 (every mass: the turn, de Sitter's weight, and
Bunch--Davies uniqueness).} \emph{In the plane spanned by the advance
and one leaf direction take polar coordinates \((\rho, \theta)\), with
\(u = \ln\rho\), and transverse momentum \(k\) in the other two
directions, \(\mu^2 = m^2 + k^2\). For the free scalar of mass \(m\) on
\(E^4\),}
\[\rho^2(-\Delta + m^2) = -\partial_\theta^2 + L_\mu,\qquad L_\mu = -\partial_u^2 + \mu^2e^{2u}.\]

\begin{itemize}
\tightlist
\item
  \emph{(a) \(L_\mu\) is Liouville's wall. It does not depend on
  \(\theta\): the mass sits in the wall on the leaf, not in the clock.
  It is self-adjoint and positive, with spectrum \([0, \infty)\) and
  eigenfunctions \(K_{i\Omega}(\mu e^u)\) (Kontorovich and Lebedev
  1938). So the generator along the turn is \(\sqrt{L_\mu}\) for every
  \(m \ge 0\), and over the full turn the covariance is}
  \[\frac1{\pi^2}\int_0^\infty\cosh\Omega(\pi - \Delta\theta)\,K_{i\Omega}(\mu\rho_1)K_{i\Omega}(\mu\rho_2)\,d\Omega
  = \frac1{2\pi}K_0(\mu|X_1 - X_2|),\] \emph{which, summed over \(k\),
  is the four-dimensional massive kernel \(mK_1(mR)/4\pi^2R\). Reflected
  through the leaf \(\theta = 0\) the form is a positive integral of
  squares, mode by mode, since
  \(\cosh\Omega(\pi - \theta_1 - \theta_2) = \tfrac12e^{\pi\Omega}e^{-\Omega\theta_1}e^{-\Omega\theta_2} + \tfrac12e^{-\pi\Omega}e^{\Omega\theta_1}e^{\Omega\theta_2}\).
  After the reconstruction this is Bisognano and Wichmann's theorem: the
  wedge's modular flow is the boost at \(\beta = 2\pi\), for every
  mass.}
\item
  \emph{(b) The quarter turn takes \(u\) to \(\ln\tau + i\pi/2\) and the
  wall to \(-\mu^2\tau^2\), and the turn's eigenfunction to
  \(K_{i\Omega}(im\tau) = -\tfrac{i\pi}2e^{\pi\Omega/2}H^{(2)}_{i\Omega}(m\tau)\):
  the positive-frequency massive mode on the expanding (Milne) leaf. On
  the concentric history the same wall is the massive field's clock: its
  level Green function is \(I_\nu(me^{u_<})K_\nu(me^{u_>})\), summing to
  the same kernel. Reflection by inversion through a sphere of the
  history is positive at \(m = 0\) and indefinite for \(m > 0\): the
  dilation carries the conformal fields, and the turn in the plane of
  the advance carries every mass at every point.}
\item
  \emph{(c) With de Sitter's weight \(2\ell^2/(\ell^2 + r^2)\) on the
  expanding leaf and \(\sigma = \ln(r/\ell)\), a massive field minimally
  coupled with the weight is, on level \(n\) and in the variable
  \(h = \varphi/\cosh\sigma\),
  \(-\partial_\sigma^2 + n^2 - (2 - m^2\ell^2)\,\mathrm{sech}^2\sigma\):
  the mass lowers the reflectionless well from depth 2 and keeps it even
  about the reflection leaf \(\sigma = 0\). Reflection through that leaf
  is positive for every \(m^2 + 12\xi > 0\), and the homogeneous level's
  floor is \(1 - \lambda^2 > 0\) with
  \(\lambda(\lambda + 1) = 2 - m^2\ell^2\). Only \(m = 0\), \(\xi = 0\)
  leaves the constant zero mode, the massless minimally coupled field
  that has no de Sitter-invariant state (Allen 1985). So the inflaton,
  with its mass, is reflection positive.} \emph{(test 652 P1--P7)}
\item
  \emph{(d) With de Sitter's weight, the reconstruction's state is the
  Euclidean vacuum of the round \(S^4(\ell)\) --- the Bunch--Davies
  vacuum --- for every \(m^2 + 12\xi > 0\), and it is the only vacuum
  the measure allows. On compact \(S^4(\ell)\) the operator
  \(-\Delta + M^2\) with \(M^2\ell^2 = m^2\ell^2 + 12\xi > 0\) has
  strictly positive eigenvalues \(n(n + 3)/\ell^2 + M^2\) and no zero
  mode, so its inverse is unique:
  \(G_E(Z) = \frac{\Gamma(h_+)\Gamma(h_-)}{16\pi^2\ell^2}\,{}_2F_1\big(h_+, h_-; 2; \tfrac{1+Z}2\big)\)
  with \(h_\pm = \tfrac32 \pm \sqrt{\tfrac94 - M^2\ell^2}\), regular at
  the antipode \(Z = -1\) and of unit Hadamard strength at coincidence
  \(Z = 1\). Every other de Sitter-invariant state --- an
  \(\alpha\)-vacuum (Mottola 1985; Allen 1985) --- has Euclidean
  function \(\cosh^2\alpha\,G_E(Z) + \sinh^2\alpha\,G_E(-Z)\), which
  diverges at the antipode as \(\sinh^2\alpha/(8\pi^2\ell^2(1 + Z))\):
  it solves the equation with a second source at the antipode, so no
  measure on \(S^4\) has it as covariance. Every non-Bunch--Davies
  primordial state is excluded.} \emph{(test 670 P1--P7)}
\end{itemize}

\emph{Proof.} (a) In polar coordinates
\(\Delta = \partial_\rho^2 + \rho^{-1}\partial_\rho + \rho^{-2}\partial_\theta^2 + \Delta_\perp\),
and \(\rho\partial_\rho = \partial_u\). The Kontorovich--Lebedev
transform diagonalises \(L_\mu\), and the angular Green function of
\(-\partial_\theta^2 + \Omega^2\) on the full turn is
\(\cosh\Omega(\pi - |\Delta\theta|)/2\Omega \sinh\pi\Omega\); with the
transform's weight \((2/\pi^2)\Omega\sinh\pi\Omega\) this is the
integral displayed. The factorisation of the hyperbolic cosine makes the
reflected form
\(\tfrac1{2\pi^2}\int d\Omega\,(e^{\pi\Omega}|A_-|^2 + e^{-\pi\Omega}|A_+|^2) \ge 0\)
with
\(A_\pm(\Omega) = \int F\,e^{\pm\Omega\theta}K_{i\Omega}(\mu\rho)\), for
\(F\) supported in \(0 < \theta < \pi\); and \(K_{i\Omega}\) is real for
real \(\Omega\). (b)
\(K_\nu(ix) = -\tfrac{i\pi}2e^{-i\nu\pi/2}H^{(2)}_\nu(x)\). On the
history, \(r^3(-\Delta + m^2)(g/r) = -g'' + (\nu^2 + m^2e^{2u})g\) in
\(u = \ln r\); \(I_\nu\) and \(K_\nu\) of \(me^u\) solve it with
Wronskian \(-1\), and an asymmetric potential makes the reflected form
rank one and indefinite. (c) With the weight,
\((D + m^2)(\cosh\sigma\,h) = \cosh^3\sigma\,(-h'' + n^2h - (2 - m^2)\,\mathrm{sech}^2\sigma\,h)\)
at \(\ell = 1\); for an even potential the decaying solutions on the two
sides are mirror images, so the reflected Green function is a positive
rank-one form, and the Pöschl--Teller well
\(-\lambda(\lambda + 1)\,\mathrm{sech}^2\sigma\) has lowest level
\(-\lambda^2\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{3}
\tightlist
\item
  Near \(Z = -1\) the hypergeometric equation
  \((1 - Z^2)G'' - 4ZG' - M^2\ell^2G = 0\) has indicial exponents \(0\)
  and \(-1\), so the solutions regular at the antipode form a
  one-dimensional space, fixed uniquely by the unit Hadamard residue
  \(1/(4\pi^2s^2)\) at \(Z = 1\), where it equals the spectral inverse
  on \(S^4\) (and reduces at the conformal point \(M^2\ell^2 = 2\) to
  the conformal vacuum \(1/(8\pi^2\ell^2(1 - Z))\)). Any nonzero
  \(\alpha\) adds \(\sinh^2\alpha\,G_E(-Z)\), which carries the \(-1\)
  exponent at \(Z = -1\). \(\square\)
\end{enumerate}

So positivity holds for massive fields at every geometry of the leaf: on
the static leaf (Proposition 3.1), at every point through the turn in
the plane of the advance (parts (a)--(b)), and on the expanding leaf
through de Sitter's weight (part (c)), where Bunch--Davies is the unique
vacuum of the measure (part (d)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-reconstruction}{%
\subsection{4. The reconstruction}\label{the-reconstruction}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Osterwalder--Schrader requires
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the postulate supplies
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
flat Euclidean space & (P), globally, not only in a tangent space \\
a distinguished reflection axis & the leaf's normal, along which it
advances (Proposition 2.1) \\
reflection positivity & Propositions 3.1, 3.3, 3.4 and 3.5: one positive
generator \\
\(SO(4)\) covariance & the symmetry of the measure on \(E^4\), below the
wall \\
\end{longtable}

\textbf{Which measure.} The leaf has one normal, so the postulate gives
one field, the leaf's normal displacement, the corrugation. Its
Euclidean measure is the Gaussian of largest entropy under the ceiling,
the field of Proposition 3.1's history {[}W1{]}. Massive scalars and the
Dirac and Yang--Mills fields are hosted: standard physics on the stage,
with their standard Euclidean measures, each shown reflection positive
about the leaf in Propositions 3.3, 3.4 and 3.5.

\textbf{The measure, the regulator, universal \(c\), and exact CPT.} The
covariance the theorem needs is a property of the measure. The leaf
breaks the symmetry of the configuration: which hypersurface, which way
it advances. That is a property of the state, not of the law, as a
charge distribution breaks the Lorentz symmetry of Maxwell's equations
without breaking the equations. The rotations in the plane of the
advance are the ones that continue to boosts. At the ultraviolet cutoff
the corrugation's wall is tied to the leaf, and the reason is reflection
positivity: a cutoff on the leaf's modes, with the dependence along the
advance left exact, keeps positivity mode by mode, whereas no
\(SO(4)\)-invariant regulator can both keep reflection positivity and
cut off the ultraviolet, since a reflection-positive invariant
propagator is a positive sum of \(1/(k^2 + m^2)\) and cannot fall faster
than \(1/k^2\) {[}W1{]}. For interacting hosted fields the wall is the
Hurwitz lattice of Proposition 3.4, which preserves one universal speed
of light through dimension 6, with first Lorentz violation
\(O((E/\Lambda)^4)\).

\emph{The wall in an accelerated detector.} With the step wall in the
leaf's frame, the massless Wightman function has the closed form
\[W_\Lambda(t, r) = \frac1{8\pi^2 r}\left[\frac{1 - e^{i\Lambda(r - t)}}{r - t} + \frac{1 - e^{-i\Lambda(r + t)}}{r + t}\right].\]
A uniformly accelerated detector at frequency \(\nu a\) responds with
Unruh's Planck spectrum carried by leaf-frame momenta up to
\(Z = \Lambda/a\): the suppression fraction \(\Phi(\nu, Z)\) is \(1\) to
\(10^{-9}\) at \(Z = 25\) and \(0.998\) at \(Z = 4\), falling to
\(0.52\) at \(Z = 1\) and \(0.03\) at \(Z = 0.3\). Because the
detector's rapidity against the leaf grows with its proper time, the
leaf-frame momenta of the modes it couples to eventually cross the wall;
its total excitation probability is therefore finite, with effective
proper-time window
\(a\tau_{\rm eff} = 2\langle\mathrm{arccosh}(\Lambda/az)\rangle \approx 2\ln(2\Lambda/a)\)
(\(7.50\) at \(\Lambda/a = 20\)) --- over a hundred rapidity units wide
for every acceleration below \(10^{25}\) m/s\(^{2}\) \emph{(test 3021
P7)}. Below the wall boosts are exact; the window marks where a boost
carries the detector's modes past it.

Two senses of \(c\) meet here and agree because \(E^4\) has one metric.
Below the wall, the complex null cone of the one Euclidean metric is the
single light cone for every field (Proposition 5.1), so \(c\) is
universal --- units converting advance into time --- and each
corrugation mode below the wall continues to a mode whose energy equals
its momentum, moving at \(c\). Above and at the wall,
\(-I_4 = R_{14}(\pi)R_{23}(\pi)\) lies in the identity component of
\(SO(4)\) (lifting to \(\mathrm{Spin}(4)\) with \(U_+(\pi) = \gamma_5\)
and \(U_+(\pi)U_-(\pi) = -I\)) and preserves both the leaf-frame wall
(\(k \to -k\)) and the Hurwitz lattice (\(-I_4 \in W(F_4)\)). By Jost's
argument (Jost 1957), \textbf{CPT is exact} at and above the wall --- a
real rotation of \(E^4\) rather than an analytic continuation --- with
Jost's step for interacting lattice fermions resting on a
reflection-positive fermion action on the Hurwitz lattice (Section 3).

\textbf{Proposition 4.1 (the boost count on the two homogeneous
histories).} \emph{On the two homogeneous histories, the boosts the
reconstruction returns are the generators of \(SO(4)\) that act
transversally to the leaf:
\(\dim SO(4) - \dim(\text{leaf-preserving})\). For parallel hyperplanes
the stabiliser of the normal is \(SO(3)\), so \(6 - 3 = 3\) boosts, and
with translations the Poincaré group. For concentric spheres every
rotation about the centre preserves the history, so \(6 - 6 = 0\)
boosts, and the reconstruction has the six-dimensional isometry group of
closed Friedmann--Robertson--Walker.} \emph{(test 612 P7)}

The transverse generators are the rotations in the planes containing the
advance, and the reconstruction continues them to boosts with their
commutators: for parallel hyperplanes it carries the Euclidean group's
representation to a unitary representation of the Poincaré group (Klein
and Landau 1983). The count applies to the two homogeneous histories; a
closed universe has no global boosts, and the reconstruction returning
none is the machinery working.

\textbf{Wick rotation acquires a referent.} In conventional practice
Wick rotation is a contour deformation justified by analyticity. Here it
is the map between the stage and its reconstruction, about the physical
axis, the leaf's normal.

\textbf{Scope.} The field equations of general relativity and quantum
field theory are taken over unchanged, and their covariance comes with
them. The signature is the output of the theorem. These are statements
about different objects, and both hold.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-budget-and-the-quarter-turn}{%
\subsection{5. The budget and the quarter
turn}\label{the-budget-and-the-quarter-turn}}

\textbf{Proposition 5.1 (the four-speed budget under the quarter turn).}
\emph{In \(E^4\) a worldline parametrised by arc length has unit tangent
\((dw, d\mathbf x) = ds\,(\cos\alpha, \sin\alpha\,\hat{\mathbf n})\),
where the one datum at a point is the tilt \(\alpha\) against the
advance. Under the quarter turn \(dw = ic\,dt\) and \(ds = ic\,d\tau\):}

\begin{itemize}
\tightlist
\item
  \emph{\(\cos\alpha = dt/d\tau\) and \(\tan\alpha = dx/dw = -i(v/c)\),
  so the tilt continues to the rapidity \(\eta\) by \(\alpha = -i\eta\),
  giving \(\cos\alpha = \cosh\eta = \gamma\),
  \(\sin\alpha = -i\sinh\eta = -i\gamma\beta\),
  \(\tan\alpha = -i\tanh\eta = -i\beta\), and \(|v| = c|\tanh\eta| < c\)
  for every real \(\eta\);}
\item
  \emph{the unit-circle identity \(\cos^2\alpha + \sin^2\alpha = 1\)
  continues to \(\cosh^2\eta - \sinh^2\eta = 1\), i.e.
  \(u\cdot u = -1\), and \(dw^2 + dx^2 = ds^2\) continues to
  \(-c^2dt^2 + dx^2 = -c^2d\tau^2\);}
\item
  \emph{the complex zero set of \(w^2 + x^2\) is \(w = \pm ix\), which
  continues to the light cone \(x = \pm ct\): one cone for every field
  because \(E^4\) has one metric, so \(c\) is units and universal.
  Reflection positivity orients the cone to \(E \ge c|\mathbf k|\), and
  on a graph leaf \(w = f(x)\) the continued metric
  \(\delta - \nabla f\nabla f\) has determinant \(1 - |\nabla f|^2\), so
  the same cone is the causal ceiling \(|\nabla f| < 1\) on the leaf;}
\item
  \emph{the Euclidean propagator \(1/(k_w^2 + k^2 + m^2)\) has its poles
  at \(k_w = \pm iE\) with \(E = \sqrt{k^2 + m^2}\); dividing by \(E^2\)
  yields the budget circle \((m/E)^2 + (k/E)^2 = 1\) with
  \(u_w = m/E = 1/\gamma = d\tau/dt\).} \emph{(test 658 P1--P7, C1--C2;
  test 612 P3)}
\end{itemize}

The pointwise identifications \(dw = c\,d\tau\) and \(ds = c\,dt\) of
Epstein's diagram are the interval's ratios, obtained directly from the
quarter turn \(dw = ic\,dt\), \(ds = ic\,d\tau\) by dividing
\(u\cdot u = -1\) by \(\gamma^2\). Because \(S^3\) and \(H^3\) are real
forms of one complex quadric, the \(E^4\) tilt with the quarter turn
yields one worldline's special-relativistic kinematics directly.

\textbf{Proposition 5.2 (velocity addition and the Gudermannian ratio
angle).} \emph{Under the quarter turn \(w = ic\,t\), a Euclidean
rotation by \(\alpha\) in the \((w, x)\) plane continues at
\(\alpha = -i\eta\) to the Lorentz boost of rapidity \(\eta\). Because
Euclidean rotations compose by adding angles, boosts compose by adding
rapidities, and the tangent addition formula}
\[\tan(\alpha_1 + \alpha_2) = \frac{\tan\alpha_1 + \tan\alpha_2}{1 - \tan\alpha_1\tan\alpha_2}\]
\emph{continues directly to Einstein's velocity addition,
\((v_1 + v_2)/(1 + v_1v_2/c^2)\). On the budget's ratio circle
\((d\tau/dt)^2 + (v/c)^2 = 1\), write
\(u_w = d\tau/dt = \cos\theta = \mathrm{sech}\,\eta = 1/\gamma\) and
\(|\mathbf u_\perp| = v/c = \sin\theta = \tanh\eta\). Then the real
ratio angle \(\theta\) is the Gudermannian of the rapidity,
\(\theta = \mathrm{gd}(\eta) = 2\arctan\tanh(\eta/2)\), linked to the
\(E^4\) tilt by \(\cos\theta\cos\alpha = 1\) and
\(\tan\theta = \sinh\eta\). What composes under the turn to give
Einstein's law is the \(E^4\) tilt \(\alpha = -i\eta\); what does not
compose linearly is the ratio angle \(\theta = \mathrm{gd}(\eta)\):
\(\mathrm{gd}(0.8) = 0.7262\), while
\(\mathrm{gd}(0.3) + \mathrm{gd}(0.5) = 0.7760\).} \emph{(test 658 P3,
P8; test 612 P3)}

The two angles play distinct roles. The \(E^4\) tilt \(\alpha\) is the
rotation angle in the \((w, x)\) plane; continued by the quarter turn to
\(-i\eta\), it adds directly and gives Einstein's addition law. The
ratio angle \(\theta = \mathrm{gd}(\eta)\) plots the real fractions
\(d\tau/dt\) and \(v/c\) on the unit circle; because \(\mathrm{gd}\) is
nonlinear, ratio angles do not add.

\textbf{Proposition 5.3 (the quarter turn).} \emph{In the real plane
spanned by an observer's normal and a leaf direction, let \(\theta\) be
the angle between the observer's normal and the leaf's normal at a
point. One rotation by \(\theta\) gives:}

\begin{itemize}
\tightlist
\item
  \emph{the mass shell: \(u_w^2 + u_\perp^2 = 1\) is \(E^2 = m^2 + p^2\)
  (Proposition 6.1);}
\item
  \emph{the lapse: the share along the observer's normal,
  \(\cos\theta\), is the clock rate. In a static vacuum it is the tilt
  of the Flamm embedding, \(\sqrt{1 - 2M/r}\). Inside matter it is that
  tilt, with the mass inside \(r\), times the focusing of radial light
  by \(\rho + p_r\) {[}R2{]};}
\item
  \emph{the horizon, at the quarter turn \(\theta = \pi/2\), where the
  leaf is edge-on to the advance;}
\item
  \emph{the Lorentzian minus sign: perpendicular twice,
  \((i\,dt)^2 = -dt^2\);}
\item
  \emph{de Sitter's static lapse: on the leaf \(S^3(\ell)\) the normals
  at polar angle \(\chi\) have overlap
  \(\hat n(\chi)\cdot\hat n(0) = \cos\chi = \sqrt{1 - R^2/\ell^2}\) with
  \(R = \ell\sin\chi\), and the static horizon is \(\chi = \pi/2\)
  (Gibbons and Hawking 1977);}
\item
  \emph{inside a black hole, \(\sqrt{1 - 2M/r} = i\sqrt{2M/r - 1}\): the
  radial direction now points along the observer's perpendicular, which
  is general relativity's ``\(r\) becomes timelike''.} \emph{(test 612
  P4)}
\end{itemize}

The same quarter turn is an element of the real Clifford algebra
\(\mathrm{Cl}(4,0)\) of positive-definite \(E^4\). With \(N\) the unit
normal and \(\hat e\) a unit leaf direction, \(I = \hat eN\) has
\(I^2 = -1\) over \(\mathbb R\), \(\hat eI = N\) and \(NI = -\hat e\). A
step \(dX = dl\,\hat e + dn\,N\) reads
\(w = \hat e\,dX = dl + dn\,I \in \mathbb R\oplus\mathbb RI \cong \mathbb C\),
reversion is complex conjugation, and \(w\tilde w = dl^2 + dn^2\) is the
four-speed budget, with light at \(dn = 0\) (\texttt{test\_631} P1, this
paper's bundle).

So \(i\) is the quarter turn in a real plane. It does not mean
imaginary. It means perpendicular to the observer's advance. Each
observer's patch is a reconstruction along their own advance, and the
patches are equivalent. On de Sitter's leaf, de Sitter's boosts are the
maps that tilt the leaf, a restacking. This is a geometric form of
static-patch complementarity. The reflection \(\delta - 2nn\) is not the
spacetime metric. Its bilinear form would make a photon, \(u_w = 0\),
spacelike. The Lorentzian time is the path length with
\(d\tau = u_w\,dt\), under which the photon is null.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{mass-as-reach-and-the-photons-missing-clock}{%
\subsection{6. Mass as reach, and the photon's missing
clock}\label{mass-as-reach-and-the-photons-missing-clock}}

\textbf{Proposition 6.1 (mass is reach along the advance).} \emph{With
\(u_w = m/E\) and \(|\mathbf u_\perp| = p/E\), the budget is
\(E^2 = m^2 + p^2\), and \(m = 0\) is \(u_w = 0\): no reach along the
advance, no proper time.} \emph{(test 612 P5)}

Mass is the advance component in two further places. The only part of
the fermion's reflection kernel that mixes chirality is
\(m\gamma_4/2\omega\), on the advance axis (Proposition 3.3). And in
vacuum Newton's potential is the static leaf's slope along the advance:
for the Flamm lift \(w = \sqrt{8M(r - 2M)}\), measured in the leaf's own
metric, \(-\tfrac12|\nabla w|^2 = -M/r\), identically for all
\(r > 2M\), since \(g^{rr} = 1 - 2M/r\) and \(w'^2 = 2M/(r - 2M)\) (test
612 P9).

\textbf{Proposition 6.2 (why the photon has no clock).} \emph{Under
\(g \to \Omega^2g\) in \(n\) dimensions, the action density
\(|F|^2\,dV\) of a \(k\)-form scales as \(\Omega^{n - 2k}\). For
\(n = 4\) and \(k = 2\) the exponent is zero: Maxwell's measure is blind
to scale, while a scalar gradient (\(k = 1\)) scales as \(\Omega^2\).
The concentric history is conformal to the cylinder
\(\mathbb R_u\times S^3\), \(u = \ln r\), so Maxwell's modes are the
leaf's curl eigenforms, and along the advance each falls off at exactly
its curl eigenvalue \(\mu\), the same at every radius of the leaf. A
mass term is not blind to scale: on the cylinder it is Liouville's wall
\(m^2e^{2u}\), the massive field's clock along the advance, carried in
the turn in the plane of the advance at every point and by de Sitter's
weight on the expanding leaf (Proposition 3.5). Through the
reconstruction Maxwell's modes continue to \(E = |\mathbf p|\), and the
budget's share along the advance is \(u_w = m/E\) (Proposition 6.1), so
\(u_w = 0\) and the photon is null.} \emph{(test 612 P6, P10)}

The same holds for any field whose measure on the history is conformal.
The corrugation of the leaf is such a field: it is minimally coupled in
\(E^4\) and conformally coupled on the history {[}W1{]}. So it moves at
\(c\) exactly.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{7. Summary}\label{summary}}

From a flat timeless \(E^4\) and one advancing hypersurface (whose
history is the stack), the Osterwalder--Schrader hypotheses are supplied
rather than imposed. The axis is physical. Positivity comes from one
positive generator, for scalars of every mass (with Bunch--Davies the
measure's only vacuum on de Sitter, excluding every \(\alpha\)-vacuum),
Dirac fields, and Yang--Mills on the Hurwitz lattice (isotropic through
dimension 6, reflection positive by site reflection, finite and gapped
at every radius), and the directional arrow comes with it. The measure
is \(SO(4)\)-covariant below the wall, \(c\) is universal from the one
metric's null cone, and \(-I_4 \in SO(4)\) makes CPT exact at and above
the wall. The Lorentz group is a coset count on the two homogeneous
histories: Poincaré for parallel hyperplanes, nothing for a closed
universe. Pointwise, the \(E^4\) tilt continues under the quarter turn
to the rapidity \(\alpha = -i\eta\), giving the interval, Einstein's
velocity addition and the universal light cone directly, while the
budget's ratio angle is the Gudermannian \(\theta = \mathrm{gd}(\eta)\).
One quarter turn gives the lapse, the horizon, the minus sign and de
Sitter's static patch. Mass is reach along the advance, and the photon's
measure, blind to scale, has none.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_612\_time\_from\_reconstruction.py}
(Python 3, sympy, numpy), 12 checks, all pass. The bundle also holds
\texttt{test\_622\_advance\_forced.py} (12 checks),
\texttt{test\_631\_gemini\_extensions\_two.py} (7 checks),
\texttt{test\_652\_massive\_positivity\_the\_turn.py} (17 checks),
\texttt{test\_656\_the\_hurwitz\_lattice.py} (8 checks),
\texttt{test\_658\_the\_quarter\_turn\_of\_the\_budget.py} (10 checks),
\texttt{test\_670\_bunch\_davies\_is\_the\_measures\_vacuum.py} (7
checks) and \texttt{test\_3021\_ext8\_unruh\_rindler.py} (10 checks),
which the table cites, all passing (83 checks total). Each script's
docstring registers its checks before the run. The run log is
\texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & P11, P12; route 1 from Proposition 3.2 (P2); routes
4--7: {[}G1{]}, {[}W2{]}, {[}W5{]}, and \texttt{test\_622} (this paper's
bundle) \\
Proposition 3.1 & P1 \\
Proposition 3.2 & P2 \\
Proposition 3.3 & P8 \\
Proposition 3.4 & \texttt{test\_656} P1--P5, C1--C3 (this paper's
bundle); Celmaster 1982, Osterwalder and Seiler 1978, Lüscher 1977
cited \\
Proposition 3.5(a)--(c) & \texttt{test\_652} P1--P7 (this paper's
bundle); Bisognano--Wichmann and Allen cited \\
Proposition 3.5(d) & \texttt{test\_670} P1--P7 (this paper's bundle);
Gibbons--Hawking, Mottola and Allen cited \\
Proposition 4.1 & P7; the continuation to boosts, cited: Klein and
Landau 1983 \\
Propositions 5.1, 5.2 & \texttt{test\_658} P1--P8, C1--C2 (this paper's
bundle); \texttt{test\_612} P3 \\
Proposition 5.3 & P4; Clifford algebra, \texttt{test\_631} P1 (this
paper's bundle) \\
Proposition 6.1 & P5 \\
§6's Newton potential as the Flamm lift's slope & P9 \\
Proposition 6.2 & P6, P10 \\
§4's regulator, accelerated detector window, and CPT & cited: {[}W1{]},
Jost 1957; Hurwitz symmetry, \texttt{test\_656} P1; detector window,
\texttt{test\_3021} P7 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  B. Allen, \emph{Vacuum states in de Sitter space}, Phys. Rev.~D 32
  (1985) 3136--3149.
\item
  J. Barbour, \emph{The End of Time}, Weidenfeld \& Nicolson, London,
  1999.
\item
  S. Bernstein, \emph{Sur les fonctions absolument monotones}, Acta
  Math. 52 (1929) 1--66.
\item
  J. J. Bisognano and E. H. Wichmann, \emph{On the duality condition for
  a Hermitian scalar field}, J. Math. Phys. 16

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1974}
  \tightlist
  \item
    985--1007; \emph{On the duality condition for quantum fields}, J.
    Math. Phys. 17 (1976) 303--321.
  \end{enumerate}
\item
  W. Celmaster, \emph{Gauge theories on the body-centered hypercubic
  lattice}, Phys. Rev.~D 26 (1982) 2955--2962.
\item
  S. Coleman, \emph{Fate of the false vacuum: semiclassical theory},
  Phys. Rev.~D 15 (1977) 2929--2936.
\item
  S. Coleman, V. Glaser and A. Martin, \emph{Action minima among
  solutions to a class of Euclidean scalar field equations}, Commun.
  Math. Phys. 58 (1978) 211--221.
\item
  J. Collins, A. Perez, D. Sudarsky, L. Urrutia and H. Vucetich,
  \emph{Lorentz invariance and quantum gravity: an additional
  fine-tuning problem?}, Phys. Rev.~Lett. 93 (2004) 191301.
\item
  A. Connes and C. Rovelli, \emph{Von Neumann algebra automorphisms and
  time--thermodynamics relation in generally covariant quantum
  theories}, Class. Quantum Grav. 11 (1994) 2899--2917.
\item
  L. C. Epstein, \emph{Relativity Visualized}, Insight Press, San
  Francisco, 1983.
\item
  G. W. Gibbons and S. W. Hawking, \emph{Cosmological event horizons,
  thermodynamics, and particle creation}, Phys. Rev.~D 15 (1977)
  2738--2751.
\item
  J. Glimm and A. Jaffe, \emph{Quantum Physics: A Functional Integral
  Point of View}, 2nd ed., Springer, 1987.
\item
  R. Jost, \emph{Eine Bemerkung zum CTP-Theorem}, Helv. Phys. Acta 30
  (1957) 409--416.
\item
  A. Klein and L. J. Landau, \emph{From the Euclidean group to the
  Poincaré group via Osterwalder--Schrader positivity}, Commun. Math.
  Phys. 87 (1983) 469--484.
\item
  M. I. Kontorovich and N. N. Lebedev, \emph{On a method of solution of
  some problems of diffraction theory}, Zh. Eksp. Teor. Fiz. 8 (1938)
  1192--1206.
\item
  M. Lüscher, \emph{Construction of a selfadjoint, strictly positive
  transfer matrix for Euclidean lattice gauge theories}, Commun. Math.
  Phys. 54 (1977) 283--292.
\item
  L. Maccione, A. M. Taylor, D. M. Mattingly and S. Liberati,
  \emph{Planck-scale Lorentz violation constrained by ultra-high-energy
  cosmic rays}, JCAP 04 (2009) 022, arXiv:0902.1756.
\item
  H. Montanus, \emph{Special relativity in an absolute Euclidean
  space-time}, Phys. Essays 4 (1991), no. 3; \emph{A new concept of
  time}, Phys. Essays 6 (1993), no. 4.
\item
  E. Mottola, \emph{Particle creation in de Sitter space}, Phys. Rev.~D
  31 (1985) 754--766.
\item
  K. Osterwalder and E. Seiler, \emph{Gauge field theories on a
  lattice}, Ann. Phys. 110 (1978) 440--471.
\item
  K. Osterwalder and R. Schrader, \emph{Axioms for Euclidean Green's
  functions}, Commun. Math. Phys. 31 (1973) 83--112; II, Commun. Math.
  Phys. 42 (1975) 281--305.
\item
  C. Rovelli, \emph{Forget time}, Found. Phys. 41 (2011) 1475--1490,
  arXiv:0903.3832.
\item
  K. G. Wilson, \emph{Confinement of quarks}, Phys. Rev.~D 10 (1974)
  2445--2459.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}R2{]} \emph{Clocks inside a star: the tilt of the Flamm embedding
  times the focusing of radial light}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322811}{10.5281/zenodo.24322811}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W2{]} \emph{The Weyl curvature hypothesis from a wall: the first
  leaves of the universe have no shape to have}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322841}{10.5281/zenodo.24322841}.
\item
  {[}W5{]} \emph{A closed universe with a tension: what a flat
  four-space base excludes in cosmology, and where the data stand in
  November 2026}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322835}{10.5281/zenodo.24322835}.
\end{itemize}

\end{document}